\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,amsmath,amsthm,mathtools,microtype,booktabs,xcolor,tikz,enumitem}
\definecolor{ink}{HTML}{123D60}
\definecolor{accent}{HTML}{006666}
\definecolor{pale}{HTML}{E7F4F2}
\usepackage[colorlinks=true,urlcolor=accent,linkcolor=ink,citecolor=accent]{hyperref}
\hypersetup{pdftitle={Approximating homomorphism counts to a fixed graph}}
\setlist{itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\sat}{\#\mathsf{SAT}}
\newcommand{\bis}{\#\mathsf{BIS}}

\newcommand{\ap}{\le_{\rm AP}}
\newcommand{\eqap}{\equiv_{\rm AP}}
\newcommand{\np}{\mathsf{NP}}
\newcommand{\rp}{\mathsf{RP}}
\newcommand{\fp}{\mathsf{FP}}
\newcommand{\PP}{\#\mathsf P}

\newcommand{\hc}{\#\mathsf{Hom}}
\newcommand{\shc}{\#\mathsf{SHom}}
\newcommand{\ccp}{\#\mathsf{Comp}}
\newcommand{\ret}{\#\mathsf{Ret}}

\newcommand{\sB}{\mathcal B}
\newcommand{\sN}{\mathcal N}
\newcommand{\cl}[1]{K^{\circ}_{#1}}

\newcommand{\cp}{\mathrm{cp}}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\term}{\#\mathsf{MultiterminalCut}(3)}

\begin{document}
\begin{center}
{\LARGE Approximating homomorphism counts to a fixed graph\par}
\smallskip
Contributed by Radu Curticapean, with no claim of authorship
\end{center}
\begin{abstract}
We classify the complexity of approximately counting homomorphisms
to a fixed graph, including disconnected targets with both trivial
and nontrivial components. Two degree tests determine when our
deterministic fully polynomial approximation scheme and exact uniform
sampler apply. If either test fails, approximation is $\bis$-hard.
For surjections and compactions, we show how to recover the ordinary
count for any one component. For loopless targets without four-cycles
we obtain a trichotomy for both coverage problems.
\end{abstract}

How much easier can it be to count colourings if we allow two more
colours? Start with proper three-colourings. Add two colours that
can sit next to themselves and each other, with no edges
between the two palettes. For a connected graph $G$ on $n\ge1$
vertices the new count is exactly
\[
             2^n+\#\{\text{proper three-colourings of }G\}.
\]
\begin{center}
\begin{tikzpicture}[vertex/.style={circle,draw=ink,fill=pale,thick,minimum size=6pt,inner sep=0pt},every path/.style={draw=ink,thick}]
\node[vertex] (a) at (0,0) {};
\node[vertex] (b) at (1,0) {};
\draw (a)--(b);
\draw (a.north west) .. controls +(-.55,.5) and +(-.55,-.5) .. (a.south west);
\draw (b.north east) .. controls +(.55,.5) and +(.55,-.5) .. (b.south east);
\node[vertex] (c) at (2.9,-.35) {};
\node[vertex] (d) at (3.9,-.35) {};
\node[vertex] (e) at (3.4,.48) {};
\draw (c)--(d)--(e)--(c);
\node[anchor=east,text=ink] at (-.65,0) {$H=$};
\end{tikzpicture}
\end{center}
The first term can be smaller than the second. On a tree the second
term is $3\cdot 2^{n-1}$. Yet the sum admits a deterministic
fully polynomial approximation scheme. The idea is to peel off leaves and
adjacent pairs while keeping the graph connected. When we put a
pair back, each vertex has at most two choices and the two lists
overlap. At most three of four choices survive. Many pairs make
the second term negligible. Few pairs leave a small set of
vertices meeting every cycle, so we can count exactly.

Require all five colours to appear and the difficulty returns.
Attach a fresh triangle to $G$ by a bridge and add a separate edge.
The edge must cover the two new colours. Each proper three-colouring
of $G$ extends in exactly $2\cdot2\cdot2=8$ ways, and each extension
even uses every non-loop edge of $H$.

Two features of this example persist for every fixed target.
For ordinary counts, the key comparison is between the degrees
available in different components. Two tests give a deterministic
FPTAS and an exact uniform sampler when both hold, and
$\bis$-hardness when either fails (Theorem~\ref{th:main}).

Requiring every colour to appear lets us recover the ordinary
count for \emph{any one} component (Theorem~\ref{th:surj}).
For loopless targets without four-cycles we go further.
Counting maps that use every colour and counting maps that
also use every edge both admit the same classification as
retractions (Theorem~\ref{th:result}).

\paragraph{AI disclosure.}
AI systems contributed to the mathematical arguments, exposition
and proof review. No claim of priority is made.
\clearpage
\section{Fixed targets and degree tests}

A homomorphism from a finite simple input graph $G$ to a fixed
finite graph $H$ is a map on vertices taking edges to edges.
The target can have loops and has no multiple edges. Vertices of
$H$ are colours. Write $Z_H(G)$ for the number of such maps and
$\hc(H)$ for the computational problem. A vertex-surjective
homomorphism uses every colour. A compaction also uses every
non-loop edge of $H$. Write $\shc(H)$ and $\ccp(H)$ for these
counts. We use $\ret(H)$ for the problem in which any subset of
input vertices may have prescribed images. The empty input has
one ordinary colouring. We treat empty targets, isolated input
vertices and loopless isolated colours by the corresponding
elementary rules.

A component is \emph{trivial} if it is a completely looped clique
$\cl{s}$ or a loopless complete bipartite graph $K_{a,b}$,
including a loopless isolated vertex. The exact counting dichotomy
of Dyer and Greenhill~\cite{DG} tests whether every component is
trivial. The approximate problem behaves differently. On a
connected source the contributions of target components add.
The count for a trivial component can make all remaining
contributions negligible, even when they are difficult to
approximate in isolation.

\subsection{The two tests}

We compare the growth of colourings in different target components.
Bipartite inputs allow a separate degree comparison on each shore,
while odd cycles restrict which components can contribute.

Count a loop once in a degree. For bipartite inputs, use the
bipartite double cover of $H$, with a left and a right copy
of every colour, joining $i_L$ to $j_R$ when $ij\in E(H)$.
Write $\sB$ for its connected components with edges, retaining
the specified shores. For $D\in\sB$ define
\[
 a_D=\max_{v\in R_D}\deg_D(v),\qquad
 b_D=\max_{u\in L_D}\deg_D(u).
\]
Thus $a_D$ bounds the number of choices for a new left vertex
given the colour of one right neighbour. A trivial $D$ is a complete
biclique with precisely $a_D$ left and $b_D$ right vertices. Let
$\sN$ be the nonbipartite connected components of $H$ itself, with
a loop witnessing nonbipartiteness. Take empty maxima to be zero.
Consider the conditions
\begin{align}
 \max_{D\in\sB} a_D^\ell b_D^r
 &\ \le\ \max_{\substack{D\in\sB\\ D\ {\rm trivial}}} a_D^\ell b_D^r
       &&\text{for all integers }\ell,r\ge1, \tag{B}\label{B}\\
 \max_{F\in\sN}\Delta(F)
 &\ \le\ \max_{\cl{s}\in\sN} s . \tag{N}\label{N}
\end{align}
For \eqref{B} one can equivalently offer the pair $(s,s)$ for a
looped clique, the two ordered pairs of maximum degrees for a
connected bipartite component with edges, and
$(\Delta(F),\Delta(F))$ for any other nonbipartite component $F$.
Indeed a connected bipartite component with edges lifts to its two
orientations. A nonbipartite component lifts to a single connected
component, since odd closed walks allow either walk parity. That
lift is complete bipartite exactly for a completely looped clique.
When \eqref{N} holds, the nonbipartite components already satisfy
their part of \eqref{B}.

\begin{theorem}\label{th:main}
For every fixed $H$ the following statements hold.
\begin{enumerate}
\item If \eqref{B} and \eqref{N} hold, then $\hc(H)$ has a
deterministic FPTAS. There is an exact uniform sampler of polynomial
expected running time on inputs with solutions, with exact detection
of zero.
\item If either test fails, then $\bis\ap\hc(H)$. A polynomial
approximate sampler for $H$-colourings would imply an FPRAS for
$\bis$.
\end{enumerate}
For connected bipartite inputs alone, \eqref{B} suffices and its
failure gives the corresponding hardness already on those inputs.
\end{theorem}

Here $\sat$ counts satisfying assignments of Boolean formulae and
$\bis$ counts independent sets in bipartite graphs. We write $\ap$
for approximation-preserving reduction in the sense of Dyer,
Goldberg, Greenhill and Jerrum~\cite{DGGJ} and $\eqap$ for mutual
reducibility. An FPRAS estimates
a count with relative error $\epsilon\in(0,1)$, including zero,
with success probability at least $3/4$ in time polynomial in the
input length and $1/\epsilon$. An FPTAS is deterministic. A
polynomial approximate sampler (PAS) uses this polynomial bound
for total variation error $\epsilon$. An FPAS uses a polynomial
in the input length and $\log(1/\epsilon)$. Our positive sampling
results also give an FPAS by independent truncation and restarting.
For all negative sampling implications below, every oracle input
has a solution.

Galanis, Goldberg and Jerrum~\cite[p.~3, Theorem 1]{GGJ} prove
$\bis$-hardness if all components of $H$ are nontrivial and
ask whether there is an $H$ giving intermediate complexity below
$\bis$. Theorem~\ref{th:main} rules out a fixed target whose count
has no FPRAS and fails to be $\bis$-hard. Goldberg, Kelk and
Paterson~\cite[Theorem 2, Lemma 7 and Section 7]{GKP} give the corresponding
sampling hardness in the absence of trivial components and a
mixed example admitting a PAS. Dyer, Goldberg and Jerrum~\cite[Theorem 2]{DGJ}
give the reduction from counting to high-precision sampling.
Under the assumption that $\bis$ has no FPRAS, our criterion thus
characterizes the existence of an FPRAS, a PAS and an FPAS for
all $H$ simultaneously. This conditional equivalence leaves open
a direct reduction from sampling to counting for general $H$.
It also leaves room for different degrees \emph{above} $\bis$.

\begin{theorem}\label{th:surj}
For every connected component $F$ of $H$,
\[
  \hc(F)\ap\shc(H),\qquad
  \hc(F)\ap\ccp(H),\qquad
  \hc(F)\ap\ret_{\le1}(H),
\]
where the last problem permits at most one prescribed input vertex.
If some component is nontrivial then all three problems are
$\bis$-hard. A PAS for any of the three solution sets would then
give an FPRAS for $\bis$. If all components are trivial, all three
counts have deterministic FPTASes and exact uniform samplers
of polynomial expected cost. In the last case even unrestricted
pinning and vertex surjectivity separately admit polynomial-time
exact counting.
\end{theorem}

Focke, Goldberg and \v Zivn\'y~\cite[Theorems 34--35 and
footnote 3]{FGZ} give the connected-target approximate
dichotomies and the reductions from $\hc(H)$ to the surjective
problems. The same authors give upper reductions from the
surjective problems to $\ret(H)$ in~\cite{FGZR}. For the lower
bound in Theorem~\ref{th:surj} it is important to extract an
individual component. Merely extracting $\hc(H)$ can leave the
hard count hidden.

\begin{example}\label{ex:triangle}
For the opening target $\cl{2}\sqcup K_3$ both tests hold with
equality. Yet all three problems in Theorem~\ref{th:surj} are
$\sat$-equivalent. They belong to $\PP$ and each recovers the
count of proper three-colourings~\cite[Theorem 1]{DGGJ}.
Replacing the triangle by the four-vertex loopless path gives
$\bis$-equivalence for these problems, by the list-homomorphism
upper bound of~\cite{GGJL} and the reductions of~\cite{FGZR}.
\end{example}

\section{The deterministic approximation algorithm}

On a connected bipartite input $G$ with $\ell,r\ge1$ vertices
on given shores, each $H$-colouring has a unique lift respecting
those shores. Thus $Z_H(G)$ is the sum, over $D\in\sB$, of the
numbers $Z_D^\cp(G)$ of shore-preserving maps. Put
$W_D=a_D^\ell b_D^r$. For a connected nonbipartite $G$ of order $n$,
sum over $F\in\sN$ and put $W_F=\Delta(F)^n$. The count for a trivial
target component equals its $W$ in either convention. For the other
components $W$ is a useful scale even on the boundary of the tests.

\begin{lemma}\label{lem:peel}
A connected simple graph on at least two vertices has a leaf, or
has two adjacent vertices of degree at least two whose simultaneous
deletion leaves a nonempty connected graph. Such a choice can be
found in polynomial time.
\end{lemma}
\begin{proof}
Suppose there is no leaf. Use an end block $B$ of the graph, or
the graph itself if it is 2-connected. In the first case let $z$
be the unique cut vertex in the block. In the second case choose
any $z$ in the block. An end block cannot be a bridge since there
are no leaves, so $B$ is 2-connected with at least three vertices.
Choose $x\ne z$ in $B$. The graph $B-x$ is connected. If it has
no cut vertex, take any neighbour $y\ne z$ of $x$ in $B$. Otherwise
choose an end block of $B-x$ whose interior omits $z$, where
the interior excludes the unique cut vertex of that end block.
Such a block exists since the block tree has at least two ends.
Some interior vertex $y$ must be adjacent to $x$ in $B$, since
otherwise the attachment of that end block would cut $B$ itself.
In both cases $B-\{x,y\}$ is connected and contains $z$. This
suffices for the whole graph. Testing every adjacent pair is
already polynomial time.
\end{proof}

Apply the lemma until one vertex remains, and let $m$ be the
number of pair deletions. The $2m$ pair endpoints meet every cycle.
Indeed on deleting them all, the remaining deletion order always
removes vertices with at most one remaining neighbour. Write
$h=\max(2,|V(H)|)$.

\begin{lemma}\label{lem:cost}
For a nontrivial $D\in\sB$ and a nontrivial $F\in\sN$, in the
respective input settings,
\[
 Z_D^\cp(G)\ \le\ h W_D \left(1-\frac1{a_D b_D}\right)^m ,
 \qquad
 Z_F(G)\ \le\ h W_F \left(1-\frac1{\Delta(F)^2}\right)^m .
\]
\end{lemma}
\begin{proof}
Reinsert vertices in reverse order. The initial vertex has at most
$h$ choices. A single vertex has a previously present neighbour, so
costs at most the corresponding degree bound. Every reinserted pair
has an edge between its vertices, and each vertex also has a
previously present neighbour. Condition on all previous colours.
In the bipartite case take one such neighbour for each and call the
two allowed neighbourhoods $S,T$ of sizes at most $a_D,b_D$.
If there were $a_D b_D$ choices for the pair, both neighbourhoods
would have full size and $S\times T$ would consist entirely of
edges. Every vertex of $S$ and $T$ would be saturated. By
connectedness $D$ would be complete bipartite. Thus at least one
choice is lost. For the nonbipartite case use the same argument
in the double cover of $F$, assigning the two new vertices
opposite shores just for this local argument. The double cover is
connected and nontrivial. The initial vertex contributes a factor
at most $h$ relative to its own scale, and multiplying proves both
bounds.
\end{proof}

\paragraph{Counting.}
Let $W$ be the largest trivial scale in the applicable test.
If there are no eligible components, return zero. Otherwise the
test ensures $W>0$, all scales are at most $W$, and the answer
is at least $W$. If
\[
                        2h^2(1-h^{-2})^m\le\epsilon ,
\]
discard the nontrivial components. The total discarded weight is at
most $\epsilon W$ by Lemma~\ref{lem:cost}. Otherwise
$m=O_H(1+\log(1/\epsilon))$. Enumerate the colours on all pair
endpoints, checking the constraints between them. The remainder
is a forest with lists imposed by these colours. Count by the
usual tree recurrence, summing over child colours allowed by the
parent. With $H$ fixed, $h^{2m}$ is polynomial in $1/\epsilon$.
All the integer counts have $O_H(n)$ bits and the threshold uses
rational arithmetic.

\paragraph{Sampling.}
Fix a rooted spanning tree of the input. For each eligible
component, choose the root colour and for every nonroot vertex
an index up to the appropriate bound $a_D,b_D$ or $\Delta(F)$.
Use fixed neighbour orderings. An index beyond the actual degree
causes rejection, as does a violated nontree edge. The disjoint
union of these proposal sets has known size at most $2h^2 W$.
Choose uniformly from this union, weighting components by the
number of proposals. Every valid map is represented exactly once
and at least $W$ proposals succeed. Repetition gives an exact
uniform sample in polynomial expected time. Drawing a uniform
integer below a specified bound by binary rejection has constant
expected trial count. The algorithm can be truncated and restarted
in independent blocks to obtain failure probability $\eta$ in
time polynomial in $n$ and $\log(1/\eta)$.

For an isolated input vertex just use $|V(H)|$ choices. On a
disconnected input use products and independent samples, budgeting
relative error $\epsilon/(4n)$ and total variation error $\eta/n$
per component, with the empty case handled separately. This proves
the algorithmic part of Theorem~\ref{th:main}.

\section{A connector with controlled relative error}\label{sec:conn}

We describe how to make a source graph connected without
significantly distorting the count being extracted. This will
be used in both hardness arguments. In the following, target
graphs and lengths of auxiliary paths are fixed constants.

\paragraph{Walk multiplicities.}
For a connected target $C$ with an edge let $A_C$ be its adjacency
matrix, putting one at a loop. Choose a sufficiently long fixed
even length $L$ and odd length $L+1$. In a bipartite $C$, the
entry $t_d(x,z)=(A_C^d)_{xz}$ is positive precisely at the
compatible parity for $d=L,L+1$. In a nonbipartite $C$, it is
positive at both lengths. This follows by connecting the endpoints,
detouring through an odd closed walk if necessary, and adding
backtracking steps. The lengths can be chosen simultaneously for
all the finitely many targets and at least three.

Take two disjoint rooted input graphs, with the second called
the payload. Join their roots by $k\ge1$ internally disjoint paths,
each of length $d$, using fresh vertices. If their root colours
are $x,z$ in $C$, there are exactly $t_d(x,z)^k$ extensions.
The input is simple and remains bipartite when the two pieces are
bipartite and the chosen orientations are compatible.

\begin{lemma}\label{lem:interp}
Consider a fixed finite set $T$ of possible positive walk counts
and nonnegative weights $w_\omega$ on configurations with
$t_\omega\in T\cup\{0\}$. Define
\[
 A=\sum_{\omega:t_\omega>0} w_\omega,\qquad
 Y_k=\sum_\omega w_\omega t_\omega^k \quad(1\le k\le |T|).
\]
There are computable constants $\alpha_k$ depending only on $T$
such that $A=\sum_k\alpha_k Y_k$ and
$\sum_k|\alpha_k|Y_k\le C A$ for a fixed $C$. The same conclusions
hold when adding the formulas for two parities.
\end{lemma}
\begin{proof}
Use coefficients of
\[
              P(X)=1-\prod_{t\in T}(1-X/t)
                    =\sum_{k=1}^{|T|}\alpha_k X^k.
\]
It vanishes at zero and takes value one at each positive count.
For the bound take $C=\sum_k|\alpha_k|(\max T)^k$.
\end{proof}

\paragraph{Precision convention for the applications.}
The ideal $Y_k$ will be accessible as actual counts divided by
known positive factors, up to additive error $O_H(\rho^N h^{O(n)})$
with fixed $0\le\rho<1$. Here $n$ is the payload order and $N$ is
a repetition count we choose. Whenever several fixed constants
of this form occur, enlarge $h$ in the error estimate or take
a larger base, and use the largest $\rho$. The desired sum $A$
will be a nonnegative integer, possibly after adding the two
parities. For clarity write $B=\sum|\alpha_k|$, counting both
parities if used. Choose $N=O_H(n+1+\log(1/\epsilon))$ so that
each additive error is at most $\epsilon/(32(1+B))$. Use the
oracle at relative error at most $\epsilon/(16(1+C))$.
The signed estimate then has absolute error at most
$\epsilon(A+1)/8$. Decode values below $1/2$ as zero.
For $A\ge1$ the remaining error is within the required relative
tolerance, with room for rounding and for any stated fixed positive
normalization. In particular interpolation here does not require
exponentially fine relative accuracy. Use independent repetition
and medians to budget failures over the calls. All factors have
polynomial bit length.

\paragraph{Sampling version.}
When sampling, one path suffices. For a configuration with $t>0$
possible paths, accepting with probability $1/t$ removes its
multiplicity. If other sources of error have total variation
at most $\gamma$ before a rejection step whose ideal success
probability is at least a constant $\kappa>0$, conditioning changes
the resulting distribution by at most $2\gamma/\kappa$ for
$\gamma<\kappa/2$ (or use $4\gamma/\kappa$ as a loose bound).
This follows by comparing each event jointly with acceptance and
then the two denominators. Thus constant-cost rejection can be
implemented with polynomial inverse accuracy using a PAS. A
failure budget for truncation and for uniform random bits can be
included by a union bound.

\section{Selecting a component by a rooted test}\label{sec:rooted}

A rooted test $T$ is a connected simple graph with a specified
vertex. Write $w_T(C,x)$ for the number of homomorphisms into a
component $C$ taking this vertex to $x$. Identifying the roots
of disjoint tests multiplies their values. We use \emph{pointed
type} for the isomorphism class of $(C,x)$. For bipartite
components, specifying that the root lies on one shore determines
the orientation of the entire component.

\begin{lemma}\label{lem:tests}
Consider a finite list of connected targets with edges, either
all bipartite or all nonbipartite. There is a computable rooted
test $T$ with the following properties.
\begin{enumerate}
\item All $w_T(C,x)$ are positive. Equal values are equivalent to
equal pointed types.
\item For every root image, some map of the test with that image
uses every vertex and every non-loop edge of its target.
\item The test is bipartite in the first case and nonbipartite in
the second.
\end{enumerate}
\end{lemma}
\begin{proof}
We use the homomorphism argument of Lov\'asz~\cite{Lov}.
Galanis, Goldberg and Jerrum~\cite[Lemmas 5--6]{GGJ} use
two-coloured tests to distinguish bipartite graphs and select a
unique maximizer. Here we need a positive count at every root
and a single test ordering all pointed types.
First allow connected tests with loops.
If two rooted targets have identical values on every such test,
they agree also on the number of injective maps with specified
root. Indeed group maps by fibre partition, passing to the
connected quotient rooted at the class of the root. Keep loops
and suppress parallel edges. Induction on the number of test
vertices gives equality for injective maps. Taking the two rooted
targets as tests gives injections both ways, hence isomorphism
by equality of the numbers of vertices and edges, loops included.

In the bipartite case any distinguishing test is bipartite, as
both counts would vanish otherwise. It is positive at all roots
under consideration by mapping to one edge. In the nonbipartite
case choose a common large odd $d\ge3$ such that all the matrices
$A_C^{d+2i}$ for $i\ge0$ have positive entries. There are common
real coefficients satisfying
\[
                        A_C=\sum_{i=0}^b u_i A_C^{d+2i}
                   \quad\text{for all }C .
\]
Indeed interpolate $s^{(1-d)/2}$ on the positive squared
eigenvalues of these finitely many symmetric matrices. The
identity holds also on zero eigenvalues. Expanding one such
identity per test edge expresses the rooted count as a linear
combination of counts for simple connected tests, with each edge
replaced by a path of the indicated length, or a cycle at its
vertex for a loop. Use distinct new interior vertices. Each new
test has positive count at every root in the list because every
required walk multiplicity is positive. At least one of the new
tests distinguishes the given pair. Thus in either case the
separating positive tests can be found by enumeration, without
computing any real coefficients.

Choose a common cycle test $T_0$ with a closed walk from every
root traversing every edge and visiting every vertex. Such a walk
exists by traversing edges in both directions. In the nonbipartite
case append an odd closed walk, and in either case pad lengths by
two at a time to a common length at least four. Thus $T_0$ has
the required parity. Take finitely many positive separating
tests $T_1,\ldots,T_b$. Use $T_0$ and $t^j$ copies of $T_j$ for
each $j\ge1$, identifying the roots. For each pair of distinct
pointed types, the logarithm of the ratio of their counts is a
nonzero real polynomial in $t$. Only finitely many integers are
excluded. Search by testing the integer counts to find one
positive $t$ that works for all pairs. The copy of $T_0$ gives
the stated coverage property.
\end{proof}

\paragraph{Breaking ties within a preferred set.}
Suppose a connected rooted graph $S$ already has positive maximum
root value, and all maximizing types belong to one of the two
classes of Lemma~\ref{lem:tests}. Identify the roots of $m$ copies
of $S$ and one separating test for that class. For sufficiently
large fixed $m$ the maximum is still attained among the original
maximizers and now by just one pointed type. The maximizing
\emph{vertices} can be numerous. A pointed isomorphism to a fixed
representative is all that will be needed. This construction also
works if the other class has zero values on $S$.

\begin{lemma}\label{lem:expose}
Suppose a fixed rooted test $S$ on a target $H$ attains a positive
maximum only at vertices of one pointed type $(F,x)$. Then
$\hc(F)\ap\hc(H)$. If $S$ is bipartite, we may instead take
the maximum over all $(D,x)$ with $D\in\sB$, $x\in L_D$,
and use shore-preserving values. In this case $\hc(D)$ reduces
to $\hc(H)$ on connected bipartite inputs, for the maximizing
type $(D,x)$. These statements for a component with edges also
transfer a PAS for the latter problem to a PAS for the following
sampling tasks on connected bipartite inputs.
\begin{itemize}
\item sampling $F$-colourings for nonbipartite $F$,
\item sampling shore-preserving colourings into the maximizing
bipartite component with a specified orientation.
\end{itemize}
\end{lemma}

\begin{proof}
For an isolated loopless target vertex the count is one on edgeless
inputs and zero otherwise. We may therefore assume the component
has an edge.

For the counting assertion take a connected input $G$ rooted at
$u$. If the desired target is bipartite, handle nonbipartite
inputs by returning zero. Isolated vertices are elementary.
Form a connected oracle query from $N$ copies of $S$ with a common
root, joined to $u$ by $k$ paths as in Section~\ref{sec:conn}.
Let $w>0$ be the maximum rooted value and $c$ the number of
maximizing root colours. In the double-cover version the source
of the query is bipartite. Fix the test root on the left and
orient the copy of $G$ according to the path parity. The
ordinary answer counts exactly the corresponding lifts.

Divide the answer by $cw^N$. For any maximizing root choose
a pointed isomorphism to the representative $(F,x)$, writing $F$
also for $D$ in the second version. Its contribution, after
summing over the $c$ choices, is precisely
\begin{equation}\label{eq:walksum}
         Y_{d,k}=\sum_{\phi:G\to F}
                 \bigl((A_F^d)_{x,\phi(u)}\bigr)^k .
\end{equation}
In the bipartite case the walk count vanishes at the incompatible
orientation, which explains the unrestricted sum. Contributions
from all other roots after division are at most
$O_H(\rho^N (2h)^n)$ for the ratio $\rho<1$ of the largest
nonmaximal value to $w$, using zero if there is none. Here the
number and lengths of paths are bounded, the root chooses its
component, and $n=|G|$. Apply Lemma~\ref{lem:interp} to the
positive walk counts. One even length recovers $Z_F(G)$ for
nonbipartite $F$. For bipartite $F$, adding the even and odd
formulas recovers $Z_F(G)$ since every assignment has one
compatible parity. This adds the \emph{counts} of the two
orientations. Use the precision convention of Section~\ref{sec:conn}.
General inputs are treated component by component.

For sampling use one even path, with the root of the payload on
the desired shore. The payload is bipartite, so at least one
assignment has positive multiplicity for a maximizing root.
Choose $N$ so that nonmaximizing roots have arbitrarily small
probability. Discard these roots. Map the payload colours by the
fixed pointed isomorphism for the observed root and accept with
probability $1/t$ for the observed endpoint walk count $t$.
For a uniform oracle this gives the uniform distribution on the
indicated solution set, with constant probability of success.
The total variation argument in Section~\ref{sec:conn} handles
a PAS. Only one specified orientation is needed below.
\end{proof}

\section{If either degree test fails}\label{sec:hard}

Suppose \eqref{B} fails at $(p,q)$ with $p,q\ge1$. Build a rooted
test as follows. Its root $x$ is on the left. Join $x$ to $y$ on
the right by a fixed long odd path of length $d$, sufficient to
have a walk between every compatible pair in every component.
Put $mp$ leaves at $y$ and $mq$ leaves at $x$. For $i\in L_D$
the rooted count is
\[
             \deg(i)^{mq}
             \sum_{j\in R_D} (A_D^d)_{ij}\deg(j)^{mp}.
\]
The largest rooted count within $D$ lies between
$(a_D^p b_D^q)^m$ and a fixed multiple of this quantity, by taking
a maximizing vertex on each shore. For sufficiently large fixed
$m$ all global maximizers are in nontrivial components. Apply
Lemma~\ref{lem:tests} to break ties and Lemma~\ref{lem:expose}
to recover the ordinary count into one connected nontrivial
bipartite graph $D$. By~\cite[Theorem 1]{GGJ} this is $\bis$-hard.

If \eqref{N} fails, take a fixed odd cycle of length $d$ large
enough to have a closed walk at every colour in every nonbipartite
component. Attach $m$ leaves at its root. The rooted count is
zero on bipartite components and is
$(A_F^d)_{ii}\deg(i)^m$ at colour $i$ of a nonbipartite $F$.
For large fixed $m$ the maximizers all lie in nontrivial
nonbipartite components. The same two lemmas and~\cite{GGJ}
give the conclusion. In particular this case is not masked by
any complete bipartite component, however large.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.12cm,y=1cm,
 dot/.style={circle,fill=black,inner sep=1.6pt},
 sel/.style={circle,draw=teal!85!black,fill=teal!10,inner sep=2.8pt}]
 \node[sel,label=above:$x$] (x) at (0,0) {};
 \node[sel,label=above:$y$] (y) at (2.5,0) {};
 \foreach \i in {1,2,3}{\node[dot] (a\i) at (-.73,1.34-.67*\i) {};\draw (x)--(a\i);}
 \foreach \i in {1,2,3,4}{\node[dot] (b\i) at (3.23,1.5-.6*\i) {};\draw (y)--(b\i);}
 \node[dot] (u) at (.7,0) {};\node[dot] (v) at (1.8,0) {};
 \draw (x)--(u) (v)--(y);\draw[dotted] (u)--(v);
 \node at (1.25,-.35) {\small odd path};
 \node at (-.73,-1.23) {\small $mq$};\node at (3.23,-1.23) {\small $mp$};
 \node[sel,label=above:$x$] (z) at (6,0) {};
 \foreach \i in {1,2,3}{\node[dot] (c\i) at (5.27,1.34-.67*\i) {};\draw (z)--(c\i);}
 \node[dot] (f) at (6.6,.6) {};\node[dot] (g) at (6.6,-.6) {};
 \draw (z)--(f) (z)--(g);\draw[dotted] (f) arc[start angle=90,end angle=-90,radius=.6];
 \node at (5.27,-1.23) {\small $m$};
 \node at (7.4,-1.23) {\small odd cycle};
\end{tikzpicture}
\caption{The two rooted tests before tie breaking. Only the numbers
of leaves grow in the comparison. The final test used in a reduction
has fixed size for the fixed target.}
\end{figure}

\paragraph{Sampling hardness with a specified orientation.}
For a nonbipartite selected $F$, Lemma~\ref{lem:expose} suffices
by Goldberg, Kelk and Paterson~\cite[Theorem 2]{GKP}, who only
need connected bipartite inputs. For a selected bipartite $D$,
the two orientations can have very different counts. We give
the small modification of~\cite[Lemmas 5--7]{GKP} needed to use
just the specified one.

In $D$ consider all ordered edges $ij$ with $i$ on the left
maximizing first $\deg(i)$ over the left shore and then $\deg(j)$
over edges with such $i$. Use the induced bipartite graph $D_{ij}$
with shores $N(j),N(i)$. It is full, meaning there is a vertex
on each side adjacent to the entire opposite shore. It is connected
and nontrivial. If it were complete, every left vertex there
would already have maximum degree. Its right vertices could have
no extra neighbours by the second maximality condition, since each
is adjacent to $i$. This would make $D$ itself complete.

For each candidate edge use the sampling reduction
of~\cite[Lemma 5]{GKP} from bipartite independent sets to
shore-preserving colourings of the full graph $D_{ij}$. Form the
disjoint union of the resulting instances on one input and error
request. Add an edge $x y$ from left to right and join $x$ to all
their right vertices and $y$ to all their left vertices. Add leaves
first to favor high $\deg(j)$ and then sufficiently many more to
favor high $\deg(i)$. Explicitly, for total instance size $q$
and desired failure $\eta$, take $M$ leaves at $y$ and $cM$
at $x$, choosing any fixed integer $c$ with
$(1-1/h)^c h<1$ and $M$ a sufficiently large constant times
$q+1+\log(1/\eta)$. Relative to a maximizing edge,
a worse second degree at equal first degree loses a factor at most
$(1-1/h)^M$. A worse first degree loses at most
$((1-1/h)^c h)^M$. There are at most $h^2$ choices and at most
$h^q$ assignments in the instances per edge. Each maximizing edge
allows at least one assignment, by using its endpoints throughout.
Thus nonmaximizers have probability at most $\eta$.

Conditioned on any maximizing colours $i,j$ of $x,y$, the
corresponding instance has the uniform shore-preserving
$D_{ij}$-colouring distribution. Apply the associated postprocessor
of~\cite[Lemma 5]{GKP}. This is a polynomial reduction for sampling,
with the error split between the oracle, the exceptional edges and
the postprocessor. The resulting PAS for independent sets on
bipartite graphs gives an FPRAS for $\bis$ by the reduction of
Jerrum, Valiant and Vazirani~\cite{JVV} in the form
of~\cite[Lemma 8]{GKP}.
This completes the proof of Theorem~\ref{th:main}.

\section{Using every target component}\label{sec:surj}

We now prove the reductions in Theorem~\ref{th:surj}. Fix a
connected target component $F$ with at least one edge. The key
difference from Section~\ref{sec:hard} is that here we can select
even a component which never wins a direct comparison. The input
will have precisely as many components as $H$. A vertex-surjective
map must then induce a bijection of components, and a compaction
has to cover every non-loop edge within the assigned components.

\subsection{Forcing a specified position in a sorted list}

To recover the count for a chosen component, we assign it a position
in an ordering of the target components. Repeated rooted tests
favour assignments that respect this order. Even isomorphic
components are distinguished by their colour sets.

Supply exactly one singleton input component per loopless isolated
colour. They are forced to these colours since no other input
component will be a singleton. For each nonbipartite target
component supply one nonbipartite input component. The remaining
input components, one for each bipartite target component with
edges, will be bipartite with edges. Nonbipartite inputs cannot
map to bipartite components. Thus any successful bijection preserves
the three groups. For the groups not containing $F$, fixed input
graphs suffice. In each nonempty group with edges take one copy
per component of the universal covering cycle from the proof of
Lemma~\ref{lem:tests}, with the appropriate parity. The total
number of ways to map the unused groups with the required coverage
is a known, strictly positive constant, including the factorial
for isolated colours. Divide by it.

For the group containing $F$ choose the test $T$ of
Lemma~\ref{lem:tests}. Index its $s$ target components $C_i$ by
nondecreasing
\[
  w_i=\max_x w_T(C_i,x),\qquad
  c_i=\#\{x:w_T(C_i,x)=w_i\}.
\]
Equal maxima occur exactly for isomorphic components. Within
each component all maximizing colours are related by automorphisms.
Choose $j$ with $C_j=F$. For position $i$ in the input, take
$iN$ copies of $T$ identified at their root. At position $j$ also
attach a connected payload $G$ at a chosen vertex $u$ by $k$ paths
of fixed common length $d$ as in Section~\ref{sec:conn}. When $F$
is bipartite we can assume $G$ is bipartite and the joined source
is bipartite for either parity. For nonbipartite $F$ the copies of
$T$ already ensure the source is nonbipartite.

Temporarily count all componentwise homomorphisms with a given
bijection $\pi$, ignoring coverage. Fix the root images $x_i$
in the assigned $C_{\pi(i)}$. The contribution of the test
vertices is
\[
               \left(\prod_i w_T(C_{\pi(i)},x_i)^i\right)^N.
\]
The largest base equals $B=\prod_i w_i^i$. For a maximum, each
root must have a maximizing colour, and the bijection must match
the sorted order up to permutations of isomorphic copies. Indeed
an inverted strict pair increases the product when swapped.
Every other base is at most $\rho B$ with a fixed $\rho<1$.
Let $P$ denote the number of sorting permutations, the product
of the factorials of the tie-block sizes.

\begin{center}
\begin{tikzpicture}[x=1.6cm,y=.9cm,
  sel/.style={draw,rounded corners=2pt,minimum width=1.15cm,minimum height=.56cm}]
  \foreach \i/\q in {1/N,2/2N,3/3N,4/4N}{
    \node[sel] (a\i) at (\i,1.3) {$\q$};
    \node[sel] (b\i) at (\i,-.2) {$w_{\i}$};
    \draw[->,teal!85!black,thick] (a\i)--(b\i);
  }
  \node[anchor=east] at (.5,1.3) {\small copies of $T$};
  \node[anchor=east] at (.5,-.2) {\small maximum};
  \node at (2.5,-.87) {\small $w_1<w_2=w_3<w_4$};
  \draw[dashed] (a2.south)--(b3.north) (a3.south)--(b2.north);
  \node[sel,fill=teal!10] (z) at (2,2.4) {$G$};
  \draw[double] (z)--(a2);
\end{tikzpicture}
\end{center}
The two assignments at the tie give the same payload count because
the tied components are isomorphic.

\subsection{The cost of enforcing coverage}

We must bound the fraction of maps lost when every required colour
or edge must appear. Conditional on the root colour, the repeated
tests have independent choices, so their counts multiply.

For a fixed target and root colour, at least one assignment of a
single test is a compaction, by Lemma~\ref{lem:tests}. Hence at most
a fraction $(1-1/w_{\max})^{iN}$ of the assignments in position $i$
miss such a copy, where $w_{\max}=\max_i w_i$. This remains true
with the payload choices fixed since the tests share just the root.
If every position has a covering copy then the whole map has the
required coverage for either problem. A union bound gives an
exponentially small error even after enforcing compaction.

Divide the count for the active group by
\[
                      P B^N \prod_{i=1}^{s} c_i .
\]
In each maximum term, identify the assigned pointed target in
position $j$ with a fixed representative $(F,x)$. The ideal answer
is exactly \eqref{eq:walksum} from Lemma~\ref{lem:expose}. The nonmaximal terms
and the coverage loss together give an additive error bounded by
\[
             O_H\left((\rho^N+(1-1/w_{\max})^N)(2h)^n\right).
\]
Indeed the number of permutations and choices of all root colours
is constant, as is the number of internal connector vertices, and
the number of assignments to the payload is at most $h^n$. Thus
the same interpolation and precision bounds recover $Z_F(G)$.
All repetitions, queries and bit operations are polynomial for
fixed $H$. For an arbitrary input use connected components and
multiply, treating an impossible component as zero.

For a PAS implication we again use just a connected bipartite
payload, one path, and the appropriate orientation. Under a uniform
sample the probability of nonmaximizing terms and the effect of
the coverage condition can both be made arbitrarily small because the
ideal normalized mass is at least one when the payload maps to an
edge. More explicitly, on the ideal distribution on maximum terms
the probability of a coverage failure is at most
$s(1-1/w_{\max})^N$. The fraction of the actual measure outside
those terms is bounded by the preceding error estimate divided by
the actual normalized count, at least $1/2$ for the chosen $N$.
Test the component assignment and root colours in the sample.
After the pointed isomorphism and the $1/t$ rejection for the
path we obtain a PAS as in Lemma~\ref{lem:expose}. This gives
the stated hardness consequence for sampling.

\paragraph{One prescribed vertex.}
Give one new vertex a prescribed colour $x\in F$ and join it to
the payload by the same $k$ paths. The actual count already equals
\eqref{eq:walksum}. No selector or coverage condition is needed. The sampling
argument is identical with no exceptional terms. This proves all
the reductions of Theorem~\ref{th:surj}. Applying~\cite{GGJ,GKP}
as in Section~\ref{sec:hard} proves the hardness claims.

\section{Approximating compactions to unions of trivial graphs}

We give details for arbitrary disconnected $H$ with all components
trivial. Ordinary homomorphisms with arbitrary pinned vertices can
be counted and sampled exactly in polynomial time, with expected
time for random bits. For each connected input component choose a
target component, and for a biclique choose an orientation. After
these choices the colours are independent and uniform in their
allowed lists. Check nonempty lists, respecting all pins. For an
isolated input vertex use one unrestricted list, or its prescribed
singleton. This is a disjoint description of all solutions.
Vertex surjectivity alone can be counted exactly by inclusion-exclusion
over unused colours, since deleting colours preserves triviality.
This also gives exact sampling by successive conditioning. We next
give a deterministic FPTAS and an exact sampler for compactions.

\paragraph{Feasible choices.}
Use the same disjoint description with no pins. Let $\mathcal U$
consist of the target vertices and non-loop edges that must be
used, and put $b=|V(H)|+2|E_{\rm nonloop}(H)|$. For each local
choice $a$ on input component $G_i$, let $W_{i,a}$ be the product
of its list sizes. Store the family $\mathcal R_{i,a}\subseteq
2^{\mathcal U}$ of subsets that can be covered in this choice.
This family is computable by enumerating the images of at most
$b$ witnesses, since any assignment to the witnesses from their
lists extends to all the other vertices independently. A combination
of choices is feasible exactly when it can cover $\mathcal U$.
Combine two families by
\[
         \mathcal R*\mathcal R'=\{S\cup S': S\in\mathcal R,\
                                                   S'\in\mathcal R'\}.
\]
A dynamic program over the input components keeps the current
family as state, starting from $\{\varnothing\}$ and multiplying
the weight by $W_{i,a}$ at each transition. There are only
constantly many states. Sum over final states containing
$\mathcal U$ to obtain the total weight $W_*$ of feasible
combinations. It is zero exactly when there is no compaction.

In each feasible combination the probability of covering all
requirements is at least $h^{-b}$. Indeed it suffices to realize
one fixed choice of at most $b$ witness colours. Sample a feasible
combination proportionally to its weight by tracing back through
the dynamic program, choose independent list colours, and reject
if coverage fails. This gives an exact uniform sample with bounded
expected number of attempts. It also shows that the true count
is at least $h^{-b}W_*$.

\paragraph{Deterministic additive estimates.}
For a subset $U\subseteq\mathcal U$ let $p_{i,a}(U)$ be the
probability of avoiding every item of $U$ under the independent
lists of the local choice. We can deterministically approximate
this number to additive error $\delta$ in time polynomial in the
input size and $1/\delta$. First remove forbidden colours from
each list, accounting exactly for the probability of survival,
which is zero if any list becomes empty. On the remaining
independent lists draw an auxiliary graph on the input vertices.
Keep an input edge just if some allowed pair produces a forbidden
edge. Take a maximal matching of size $m$. If
$(1-h^{-2})^m\le\delta$, output zero. The matched constraints are
independent and each fails with probability at least $h^{-2}$.
Otherwise the $2m$ endpoints cover all relevant edges. Enumerate
their list assignments and check the remaining unary restrictions
independently. This gives the exact answer in polynomial time since
$m=O_H(1+\log(1/\delta))$.

\paragraph{Avoiding cancellation.}
For each $U$ perform the same dynamic program on families using
weights $W_{i,a}\widehat p_{i,a}(U)$, with the estimates clipped
to $[0,1]$. Keep the original feasibility filter. A product of
$m'$ probabilities changes by at most $m'\delta$ by telescoping.
Thus the error of this final sum is at most $n\delta W_*$.
Inclusion-exclusion over $U$ gives the compaction count to additive
error at most $2^{|\mathcal U|}n\delta W_*$. Set
$\delta=\epsilon h^{-b}/(2^{|\mathcal U|}\max(1,n))$.
The lower bound on the true count proves the relative guarantee.
Only polynomial bit lengths are needed, since the nonzero local
probabilities can be computed as exact integer counts divided by
$W_{i,a}$. This finishes the proof of Theorem~\ref{th:surj}.

\section{Recognizing the degree criterion}

Condition \eqref{N} compares integers. Condition \eqref{B} has an
elementary geometric interpretation. Associate to an oriented
component the point $(\log a_D,\log b_D)$. Then every point must
belong to the downward closure of the convex hull of the points
of trivial components. Indeed the supporting linear functionals
of interest have nonnegative coefficients. A strict violation in
any such direction persists in a nearby strictly positive rational
direction, which can be scaled to integer coefficients. Conversely
every positive direction is monotone on the downward closure.

\begin{example}
Let the trivial components be $K_{16,1}$ and $K_{4,4}$. Add
$K_{8,2}$ with one edge deleted. Its degree pair is $(8,2)$,
which is not bounded coordinatewise by either of the displayed
pairs. Nevertheless $8^\ell 2^r$ is the geometric mean of
$16^\ell$ and $4^{\ell+r}$. The reversed orientation is covered
as well. Theorem~\ref{th:main} gives a deterministic FPTAS.
Changing the deleted-edge component to $K_{9,2}$ minus one edge
violates \eqref{B} at $(1,1)$, giving $\bis$-hardness.
\end{example}

The entire fixed-target theorem is unconditional. A strict failure
of \eqref{B} can be found by integer search and a working
approximation algorithm in the good case uses the actual input
shore sizes only. We give more detail about deciding the criterion
uniformly from $H$. This distinction avoids silently treating
equality of abscissae in a logarithmic diagram as a rational
operation.

\begin{theorem}\label{th:log}
Deciding the conjunction of \eqref{B} and \eqref{N} from $H$
and deciding, for four rationals $u,v,x,y>1$, whether
\begin{equation}\label{eq:logs}
                     \log u\log v=\log x\log y
\end{equation}
are Turing equivalent. For the reduction from the logarithm problem
it suffices to use bipartite targets consisting of two complete
bicliques and one biclique missing one edge. Under the assumption
that $\bis$ has no FPRAS this equivalence holds also for deciding
FPRAS existence for $\hc(H)$.
\end{theorem}

\begin{proof}
Given an equality test for \eqref{eq:logs}, we can compare two such products
by testing equality first, then using rational approximations
with decreasing certified error bounds if the products are unequal.
For any candidate point $(a,b)$ in \eqref{B} we ask whether
there exists a positive rational $z=\ell/r$ with
\[
                  z\log(a/c)>\log(d/b)
\]
for every trivial $(c,d)$. Zero and sign cases are determined
by rational arithmetic. The remaining positive bounds on $z$
are ratios of positive logarithms of rationals. A finite system
of strict bounds is feasible exactly when its open real interval
is nonempty. Comparisons reduce to \eqref{eq:logs} as claimed.

Conversely, we first test the strict sign
$\log u\log v>\log x\log y$. Replace $x$ by $xu$ and $v$ by
$vy$, preserving the sign and making both putative endpoints
$\log x/\log u$ and $\log v/\log y$ greater than one. Use the
new symbols $x,v$ from here on. Choose positive integers $A,B$
large enough that
\[
         (A/u,Bx),\qquad (Ay,B/v),\qquad (A,B)
\]
are integral pairs with both entries at least two and the first
entry at least the second in each. We can first clear denominators
on the second entries and then choose a sufficiently large
multiple on the first. Use the first two pairs as sizes of complete
bicliques and the third for a biclique missing one edge. The latter
is connected and nontrivial and has the displayed degree pair.
All reversed pairs are offered automatically. By symmetry we need
consider only $z\ge1$, where the displayed orientations are the
larger ones. Strict violation of the test means precisely
\[
                     \frac{\log x}{\log u}<z<
                     \frac{\log v}{\log y}.
\]
It occurs if and only if the desired strict inequality holds.
Calling this test for both strict signs decides equality.
\end{proof}

For example, the four exponentials conjecture in logarithmic
form~\cite[Conjecture 2.48]{Wald} suffices to make the criterion
decidable. It would imply that a singular $2$-by-$2$ matrix with
the four indicated logarithms as entries has its rows or its
columns dependent over $\mathbb Q$. Such dependence is decidable
by comparing prime valuation vectors of the underlying rationals.
No converse to this implication is asserted. Theorem~\ref{th:log}
identifies an equality \emph{decision problem}, which is distinct
from proving the transcendence conjecture.

\section{Adding a looped clique}

Let $F$ be connected and nontrivial. The opening example has a
sharp threshold. For $H=F\sqcup\cl{s}$, Theorem~\ref{th:main}
gives an FPTAS as soon as $s\ge\Delta(F)$. Below this threshold,
\[
                 \hc(H)\eqap\hc(F).
\]
One direction adds the explicit clique contribution on each
connected input. For the other, the odd-cycle test selects $F$
if it is nonbipartite. If $F$ is bipartite, a sufficiently
unbalanced choice of shore sizes violates \eqref{B}. Either
orientation recovers the same ordinary count after summing
over the two orientations of the input.

For every $s$, Theorem~\ref{th:surj} recovers $\hc(F)$ from
either coverage problem. We now ask how much more coverage can
force within a single component.

\section{Two forms of coverage}\label{sec:coverage}

From here through Theorem~\ref{th:result} all targets are loopless.
We take $0<\varepsilon\le1/2$ in the reductions.

A tree is a star if at most one vertex has degree greater than
one. It is a caterpillar if deleting its leaves leaves a path, a
single vertex or the empty graph. A graph is square-free if it
has no cycle of length four, whether induced or otherwise.

\begin{theorem}\label{th:forest}
For every fixed forest $H$ the following table applies to each of
$\shc(H)$ and $\ccp(H)$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Components of $H$ & Complexity\\
\midrule
All stars & $\fp$\\
All caterpillars, at least one nonstar & $\eqap\bis$\\
At least one noncaterpillar & $\eqap\sat$\\
\bottomrule
\end{tabular}
\end{center}
In the third row hardness holds for bipartite inputs with exactly
as many connected components as $H$, with a dominating set of
size at most $|V(H)|$, and with a solution. A randomized
polynomial-time sampler within total variation distance $1/5$
of uniform on these solutions would imply $\rp=\np$.
\end{theorem}

Subdivide each edge of a $q$-leaf star once to obtain $J_q$.
For $q\ge3$ the ordinary count $\hc(J_q)$ is AP-equivalent to a
ferromagnetic $q$-state Potts partition function~\cite[Theorem 10]{GJ}.
Both coverage problems are $\sat$-equivalent. A separation therefore
depends on whether this Potts problem is $\sat$-hard, just as
for retractions~\cite[Corollary 4]{FGZR}.

\paragraph{Earlier work.}
Focke, Goldberg and \v Zivn\'y give exact algorithms for the first
row~\cite[Theorems 2 and 3]{FGZ} and the $\bis$ upper bound in the
second via retractions~\cite[Theorems 5 and 18]{FGZR}. They later
extended the retraction classification to square-free targets
with loops and noted the resulting upper bounds for coverage
\cite[Theorem 2 and Remark 4]{FGZSquare}.
For the second row's lower bound, Theorem~\ref{th:surj} recovers
the ordinary count for a nonstar component, which is $\bis$-hard
by~\cite[Theorem 1]{GGJ}. For connected targets the reduction was
already known~\cite{FGZ}. All counts here belong to $\PP$ and
reduce parsimoniously to $\sat$ by encoding a deterministic
verifier with unique gate values.

Theorem~\ref{th:result} extends the table to every loopless
square-free graph by placing all targets with a cycle in the
third row. The key issue is the lower bound in that row. We use
the three-terminal gadget of~\cite[Lemma 17]{FGZR}, which
builds on~\cite{GJ}. Their gadget has four prescribed colours.
We show how to obtain them, up to multiplicity and exponentially
small error, using coverage alone. We give details also for
disconnected targets, where even the assignment of components
is initially unknown.

\section{How to fix three terminals in a tree}\label{sec:picture}

Let $T$ be a noncaterpillar tree and let $C$ be its induced tree
on the nonleaves. A connected dominating set in $T$ must contain
every vertex of $C$. Indeed, deletion of a nonleaf separates $T$
into at least two components. A connected set avoiding that
vertex lies in at most one, so it cannot dominate the others.

Put a copy of $C$ in the input and make every other vertex
adjacent to it. Under a surjection its image is connected and
dominating in $T$. Since $|C|$ vertices have to cover all of $C$,
the restriction is a bijection and hence an automorphism of $C$.
The numbers of leaves of $T$ hanging from the vertices of $C$
need not be preserved by this automorphism. Write $d(c)=d_T(c)$.
Put $N d(c)$ private pendant vertices at each $c\in C$. Before
requiring coverage, their contribution under an automorphism
$\pi$ is
\[
  \left(\prod_{c\in C}d(\pi c)^{d(c)}\right)^N .
\]
This is maximized precisely when $\pi$ preserves every $d(c)$,
by strictness in the rearrangement inequality for unequal values.
Then it extends to an automorphism of $T$. Coverage of all leaves
fails on an exponentially small fraction of these assignments.
The identity is one of the maximizers.

Since $C$ branches, it supplies $w$ with three neighbours
$a_1,a_2,a_3$ in $C$. All have at least two neighbours in $T$.
Those are exactly the four prescribed vertices needed below.
For a connected input mapping onto a tree, hitting every vertex
already hits every edge, since every edge is a bridge. With one
input component per target component the same reasoning works
componentwise, once the assignment of components is handled.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.05cm,y=.82cm, every node/.style={font=\small},
 core/.style={circle,fill=teal!70!black,inner sep=2.6pt},
 loose/.style={circle,draw,fill=white,inner sep=2.2pt},
 med/.style={circle,draw=teal!70!black,fill=teal!12,inner sep=2.4pt}]
\node[core,label=left:$w$] (w) at (0,0) {};
\foreach \y/\i in {1.5/1,0/2,-1.5/3} {
 \node[core,label=above:$a_{\i}$] (a\i) at (1.3,\y) {};
 \draw[teal!70!black,thick] (w)--(a\i);
 \node[loose] (b\i) at (2.65,\y) {};
 \draw (a\i)--(b\i);
}
\node at (1.3,-2.16) {Target $J_3$};
\begin{scope}[xshift=4.5cm]
\node[core,label=left:$w$] (z) at (0,0) {};
\foreach \y/\i in {1.5/1,0/2,-1.5/3} {
 \node[core,label=above:$a_{\i}$] (t\i) at (1.55,\y) {};
 \draw[teal!70!black,thick] (z)--(t\i);
 \node[med] (m\i) at (3.4,\y) {};
 \draw[teal!70!black] (t\i)--(m\i);
 \node[right] at (3.55,\y) {$M_{\i}$};
}
\node[loose,label=above:$u$] (u) at (2.55,2.1) {};
\node[loose,label=below:$v$] (v) at (2.55,-2.1) {};
\foreach \i in {1,2,3} {
 \draw[gray] (u)--(m\i) (v)--(m\i);
}
\draw[gray] (u)--(z) (v)--(z);
\node at (1.75,-2.92) {Input for a single edge $uv$};
\end{scope}
\end{tikzpicture}
\caption{The filled vertices form the connected dominating set.
At right each shaded circle stands for a group of new vertices
with identical neighbours. The pendant vertices used for amplification
are omitted. There is no direct edge $uv$ in the input.}
\end{figure}

\section{The cut calculation with four designated colours}

The problem $\term$ has as input a connected graph $G$ with
$n$ vertices, $m$ edges and three distinct terminals, together
with a positive integer $B$. Every edge set separating the three
terminals pairwise has size at least $B$. We want the number $L_B$
of such sets of size $B$. This promise counting problem is
AP-equivalent to $\sat$ by~\cite[Lemma 5]{GJ}. The promise permits
$L_B=0$. We return zero directly if $B>m$.

Suppose a fixed part of the input has four distinguished vertices
$w,a_1,a_2,a_3$, with edges $wa_i$. Suppose for the moment that
their images are fixed as $z,b_1,b_2,b_3$, where the $b_i$ are
three distinct neighbours of $z$ in a square-free target and
$d(b_i)=d_i\ge2$. Identify the three terminals of $G$ with the
$a_i$. Place every other vertex of $G$ adjacent to $w$.
These vertices and the terminals are called spins. Do not retain
the edges of $G$. For each edge $uv$ of $G$ introduce $M_i$ new
vertices adjacent to $u,v,a_i$, for each $i=1,2,3$, dropping
duplicate incidences when an endpoint is a terminal. The
resulting graph is simple. Every new vertex has a neighbour
among the four distinguished vertices.

For fixed spin colours in $N_H(z)$, an edge whose two ends both
have colour $b_i$ contributes $d_i^{M_i}$. Every other edge
contributes one. Indeed, two different neighbours of $z$ have only
$z$ as a common neighbour. This calculation includes the case that
the two ends agree on an unselected colour. We call an edge
\emph{rewarded} when its two ends have the same selected colour.
Two consequences are useful.
\begin{itemize}
\item Every edge of the added graph has an image incident with
one of the four distinguished colours. This holds even
\emph{before} proving distinctness of the $b_i$. If a spin colour
differs from the $b_i$ for its group, the new common neighbour
must map to $z$. If it agrees, the edge already hits $b_i$.
\item The unrewarded edges of $G$ separate the terminals. At
most $m-B$ edges are rewarded. Equality corresponds bijectively
to size-$B$ cuts. In fact deleting a minimum cut leaves exactly
three connected components. Any component without a terminal
could be joined to another by restoring a deleted edge, and
any deleted edge within a component could also be restored.
In the equality case the terminal forces the colour on its
entire component. Conversely each size-$B$ cut gives exactly
that assignment.
\end{itemize}

Here is a precise choice of multiplicities. Set $h=\max(2,|V(H)|)$
and $\delta=\varepsilon/100$. We can choose positive integers
$M_1,M_2,M_3$, polynomial in $n,m,1/\varepsilon$, so that
\begin{equation}\label{eq:calibrate}
 W=d_1^{M_1}\ge 4h^n/\delta,\qquad
 (1+\delta/m)^{-1}
 \le d_i^{M_i}/W \le 1+\delta/m\quad(i=1,2,3).
\end{equation}
For completeness, choose a positive integer $R$ with
$2^R\ge4h^n/\delta$ of size $O(n+\log(1/\delta))$. For both
$\alpha_i=\log d_1/\log d_i$, $i=2,3$, the pigeonhole principle
on $Q^2+1$ points in a $Q$-by-$Q$ grid gives $1\le q\le Q^2$ and
integers $p_i$ with $|q\alpha_i-p_i|\le1/Q$. Take
$Q=\lceil 8hmR/\delta\rceil$. Then $p_i>0$ and the choices
$M_1=Rq$, $M_i=Rp_i$ work, since the log ratios in
\eqref{eq:calibrate} have absolute value at most
$R\log h/Q\le\delta/(8m)$. All three powers can be found by
search up to $R(hQ^2+1)$ for the exponents and testing
\eqref{eq:calibrate} by integer arithmetic. This is the same
simultaneous approximation idea used in~\cite[Lemma 17]{FGZR}.

Let $F$ be the number of extensions provided by the spins and
the common neighbours. It depends only on $d(z)$ and the ordered
triple of degrees $d_i$. From the bijection for equality and
the at most $h^n$ remaining spin assignments,
\begin{equation}\label{eq:cut}
 e^{-\delta} L_B
 \ \le\ \frac{F}{W^{m-B}}\
 \le\ e^\delta L_B+e^\delta h^n/W
 \ \le\ e^\delta L_B+\delta.
\end{equation}
The same construction works for finding an optimum cut from
samples without knowing its size. Use \eqref{eq:calibrate} with
a fixed small $\delta$. Then apply \eqref{eq:cut} with $B$
equal to the unknown optimum only in the analysis.

\section{A general way to obtain the four colours}\label{sec:general}

We give a finite criterion for disconnected square-free targets.
Remove isolated vertices for the moment and suppose $H$ has
components $H_1,\ldots,H_s$, each with an edge. In every component
choose a nonempty vertex set $C_j$ inducing a connected graph.
Write $C=\bigcup_j C_j$. There are two basic choices of requirement.
\begin{description}[leftmargin=2.2em,style=nextline]
\item[(D)] Each $C_j$ dominates $H_j$.
\item[(V)] Each $C_j$ is a vertex cover of $H_j$.
\end{description}
For (V) these sets also dominate their components. In either
case we can optionally impose the following further requirement.
Fix a graph $P$ with $s$ connected components. Require a
homomorphism $P\to H[C]$ that hits all vertices of $C$. Here
$P$ is a fixed test graph in the criterion, never part of the
varying input. In the absence of the optional requirement take
all sets satisfying (D) or (V).

\begin{theorem}\label{th:anchor}
Suppose that, for the chosen requirements, there is a feasible $C$
of minimum total cardinality for which $H[C]$ has a vertex of
degree at least three, with three neighbours of degree at least
two in $H$. Then $\ccp(H)$ is $\sat$-equivalent. Under (D),
$\shc(H)$ is also $\sat$-equivalent. The hardness is on positive
instances with a dominating set of size at most $|V(H)|$, and
exactly one component per target component. The sampler
consequence of Theorem~\ref{th:forest} holds as well. If $H$ is
bipartite, so are the constructed inputs.
\end{theorem}

\begin{proof}
Among all minimum sets with a branch as in the statement, choose
one maximizing $\sum_{c\in C}d(c)$, where $d=d_H$. Denote the
branch and its selected neighbours by $w,a_1,a_2,a_3$. Take
an unlabelled copy of $H$ in the input, with this set $C$
distinguished in the construction. Add the cut gadget at these
four vertices with \eqref{eq:calibrate} for $d_i=d(a_i)$, and
$Nd(c)$ private pendant vertices at each $c\in C$. We specify
$N$ below. Each input component remains connected, and $C$
dominates the input. All vertices are unpinned.

A surjection maps the input components bijectively to the target
components. For (D) its image $C'$ of $C$ is again connected in
each component and dominating. For (V) we consider a compaction.
Every edge of the original copy of $H$ touches $C$, as does each
pendant edge. The first observation in the cut calculation applies
to the added edges, so $C'$ is a vertex cover. In either case,
when the test $P$ is present, composition $P\to H[C]\to H[C']$
preserves the requirement. Thus minimality forces the map on
$C$ to be injective. In particular $w$ has three distinct
neighbours in the image. None of these can be a leaf of $H$.
If one were a leaf, send it to a different selected neighbour
and fix the other vertices of $C'$. This gives a homomorphism
onto a smaller set still satisfying the requirements, including
the optional one by composition. The original leaf is dominated
and its edge is covered by the image of $w$.

Consequently $C'$ is another candidate in our degree-sum
maximization. Write $f$ for the map on $C$. Its unrestricted
pendant count is $A_f^N$, where
\[
 A_f=\prod_{c\in C} d(f(c))^{d(c)},\qquad
 A=\prod_{c\in C} d(c)^{d(c)} .
\]
The following inequality is useful even when $C'$ has a
different degree multiset.
\begin{equation}\label{eq:entropy}
 \log(A_f/A)
 =\sum_{c\in C}d(c)\log\frac{d(f(c))}{d(c)}
 \ \le\ \sum_{c\in C}\big(d(f(c))-d(c)\big)\ \le\ 0.
\end{equation}
Equality throughout is equivalent to degree preservation at
each $c$. The identity works. Thus all maximizers have exactly
the parameters needed for the same extension count $F$ of
\eqref{eq:cut}. This argument uses integers to choose $C$.

It remains to count the fixed-sized part and verify coverage.
Let $K$ count maps of the original copy of $H$ to $H$ with
component bijection, admissible image $C'$, injection on $C$
and degrees preserved there. For compactions include in $K$
only maps covering all target edges with neither endpoint in $C'$.
Those edges cannot be hit by the gadget or the pendants. For
surjections no such extra test is needed. The identity shows
$K\ge1$ and $K$ is computable by constant-size enumeration.
All target edges incident to $C'$ can be covered by the
pendants. In an independent uniform choice of their colours,
the probability that any such incidence is missed is at most
$h^2(1-1/h)^N$ by a union bound. Covering all these incidences
suffices for vertex coverage since $C'$ dominates.

Write $r$ for the number of input vertices before the private
pendants. For a strict loser $A_f\le A-1$, so choose $N$ large
enough that
\[
 h^2(1-1/h)^N\le\delta,\qquad
 h^r(1-1/A)^N\le\delta .
\]
This needs $N=O_H(r+\log(1/\delta))$ and can be done by integer
arithmetic. Increasing it to at least $h$ ensures that individual
pendant assignments can hit every required neighbour. For either
requested answer $Z$ we have proved
\[
 (1-\delta)F\ \le\ \frac{Z}{KA^N}\ \le\ F+\delta.
\]
Together with \eqref{eq:cut}, a relative $\delta$ oracle answer
divided by $KA^N W^{m-B}$ is less than $1/2$ if $L_B=0$
and is within relative $\varepsilon$ of $L_B$ otherwise,
on the oracle success event. Return zero below the threshold.
All integers used have polynomial bit length. In particular
the zero case of the promise problem was recovered with
a strictly positive oracle query. The identity extends by
sending all common neighbours to $w$, using any permitted
spin choices and arranging the pendant coverage.

An isolated component of $H$ is treated by adding one isolated
input vertex. With one input component per target component,
these isolated inputs are assigned bijectively to those targets,
contributing a known factorial. They add one each to the
dominating set size. For bipartite $H$ the gadget fits the
bipartition with all spins on the side opposite $w$.

Finally take $\delta=1/1000$ in the construction, independently
of $B$. In the uniform distribution at least $1-5\delta$ of
the mass comes from maximizing maps with an optimal cut by
\eqref{eq:cut} and the preceding estimates. From such a map
read the unrewarded edges using the actual terminal images.
A sampler of total variation error $1/5$ therefore produces
an optimum with probability above $1/2$. Verify the separating
cut and its size before accepting a yes instance of the
ordinary three-terminal cut decision problem. This yields an
$\rp$ algorithm for an $\np$-complete problem~\cite{Dahl}.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{th:forest}]
For every component with at least three vertices choose
its nonleaves. These form a minimum connected dominating set,
by the argument in Section~\ref{sec:picture}. For a single
edge choose either endpoint. Isolates are handled separately.
A noncaterpillar tree supplies the required branch. Apply
Theorem~\ref{th:anchor} under (D) without a test, and combine
with the first two rows proved in Section~\ref{sec:coverage}.
\end{proof}

\section{When a square-free target has a branch away from the leaves}
\label{sec:shortcut}

For a connected graph $J$ with at least three vertices, let
$D(J)$ be the graph induced by the vertices of degree at least
two. This is connected, and it is both dominating and a vertex
cover. For a single edge let $D(J)$ be one chosen endpoint.

\begin{theorem}\label{th:shortcut}
Let $H$ be a bipartite graph without a square. If some $D(H_i)$
has a vertex of degree at least three, then
$\ccp(H)\eqap\sat$. If $H$ has no six-cycle either, then also
$\shc(H)\eqap\sat$. In both cases the promise and sampling
conclusions of Theorem~\ref{th:anchor} hold.
\end{theorem}

\begin{proof}
Ignore isolated components and use
$P=\bigsqcup_i D(H_i)$ as the optional test. For compactions
use (V), and for surjections use (D) with girth at least eight.
A feasible set exists, by using $D(H_i)$ in each component.
Choose a minimum feasible $C$. A component $S=H_j[C_j]$ of
order at least three contains no leaf of $H_j$, since it could
be folded to another neighbour of its support as in
Theorem~\ref{th:anchor}. If any $S$ branches we are done. Suppose
all are paths or cycles. Write $D_j=D(H_j)$ and use diameter
zero for a singleton.

We claim that
\begin{equation}\label{eq:diam}
 \operatorname{diam}D_j\le\operatorname{diam} S,
\end{equation}
strictly for paths whenever $D_j$ has a vertex outside $S$ and
$|S|\ge3$. A singleton dominating its component gives a star.
If $|S|=2$, every outside vertex has a neighbour in $S$. There
can be no outside nonleaf, as a second neighbour would produce
a triangle or a square. This proves \eqref{eq:diam} for the two
small orders. In what follows $S\subseteq D_j$.

Every $x\in D_j\setminus S$ lies on a short path between
distinct vertices $u,v$ of $S$. In (V), both neighbours are in
$S$, and the path has length two. In (D), one neighbour is in
$S$. Another is either in $S$ or adjacent to a vertex there,
giving length two or three. The endpoints cannot coincide by
bipartiteness. All vertices on this path are in $D_j$.
Write $a,b$ for the lengths to $u,v$ along the path and $t=a+b$.
In (V) we have $t=2$ and $\operatorname{dist}_S(u,v)\ge4$.
In (D) we have $t\le3$ and $\operatorname{dist}_S(u,v)\ge5$.
In particular the path shortens the distance in $S$ by at
least two.

Suppose first $S$ is a path of length $r$. Its endpoints
are closer than $r$ in $D_j$ if there is any such shortcut.
For $x$ outside and $y\in S$, the sum of the two bounds for
their distance via $u,v$ is at most
$2r-\operatorname{dist}_S(u,v)+t<2r$.
For two outside vertices use the two shortcut endpoints on
the left for one bound and the two on the right for the other.
If all shortcut spans are at least $p$ and lengths at most $q$,
the sum is at most $2(r-p)+2q<2r$, using $(p,q)=(4,2)$
or $(5,3)$. This proves strictness.

Suppose $S$ is a cycle of length $2k$. For $x$ outside and
an arbitrary $y$ in $D_j$, take $y'\in S$ at distance at most
one from $y$, and take the antipode $z$ of $y'$ on $S$. If
$\operatorname{dist}_{D_j}(x,y)>k$, both
$\operatorname{dist}_S(u,z)\le a$ and
$\operatorname{dist}_S(v,z)\le b$, since distance from $y'$
on $S$ equals $k$ minus distance from $z$. This contradicts
the lower bound on the span. This proves \eqref{eq:diam}.

The surjection from $P$ assigns its components by a permutation.
If $D_i$ maps onto $H_j[C_j]$, its diameter is at least that
of $H_j[C_j]$. Summing these inequalities and
\eqref{eq:diam} forces equality everywhere. All components with
path sets therefore have $D_j$ a path. A path of diameter $k$
cannot map onto a $2k$-cycle since it has too few vertices.
Thus cycle sets are assigned to cycle sets, of the same length.
For $k=3$ there is no shortcut by the span condition. For
$k\ge4$ the map on the $2k$-cycle of the source must be a
cycle isomorphism. Otherwise the closed walk of length $2k$
has zero winding, covers at most $k+1$ consecutive vertices,
and even with all distance-one extensions hits at most
$k+3<2k$ vertices. But a cycle isomorphism cannot respect any
of the shortcuts just exhibited. Consequently no $D_i$ has a
branch, contrary to the hypothesis.
\end{proof}

\section{Cycles with pendant leaves}\label{sec:cycle}

\begin{theorem}\label{th:cycle}
Let $J$ consist of an even cycle of length $2k\ge6$ and any
number of pendant leaves at each of its vertices. Deciding
existence of a surjection, or of a compaction, to $J$ is
$\np$-complete on connected bipartite inputs. In particular
both counts are $\sat$-equivalent, also for any fixed $H$
having $J$ as a component.
\end{theorem}

For bare cycles see the compaction and vertex-surjectivity
results of Vikas~\cite{Vikas,VikasComp}. We give a proof that
also handles arbitrary multiplicities of leaves. Our use of
a shared diagonal is related to Chen's global gadget construction
for surjective constraint satisfaction~\cite[Section 3]{Chen}.
We prove the necessary statements about cycle powers directly.

\subsection{Two behaviours of a cycle power}

We use powers of the target cycle to encode choices. The reduction
depends on whether the shared diagonal winds around the cycle or
folds back on itself.

Let $Q=C_{2k}$ with vertices the integers modulo $2k$.
Denote by $P_d$ the component of its direct power on the
$d$-tuples with all entries of the same parity. Each step
changes every coordinate by $1$ or $-1$. The distance between
two tuples is the maximum of the $d$ cycle distances as all
coordinates have the same distance parity and a shorter walk
can be padded by backtracking. The constant tuples form the
\emph{diagonal} copy of $Q$.

\begin{lemma}\label{lem:power}
For a homomorphism $P_d\to Q$, either the diagonal maps by a
cycle automorphism and the map is a coordinate projection up to
that automorphism, or the map lifts to the integer line.
A lift is an integer value at each tuple, reducing modulo $2k$
to the given value, with adjacent values differing by one.
\end{lemma}

\begin{proof}
Work first in the infinite grid of integer tuples of common
parity, with the same steps. Sum the signed image steps, which
are well-defined since $2k\ge6$. Two walks of length two with
the same ends have equal sums, as the difference is a multiple
of $2k$ of magnitude at most four. The signs in any one
coordinate may therefore be exchanged between successive
steps without changing the sum. In any closed walk of the grid
we may sort each coordinate separately to put all its positive
steps first. The resulting walk retraces itself, so its sum
is zero. Hence the map lifts on the grid to an integer function $g$.

Translation by $2k$ in coordinate $i$ changes $g$ by a constant
$2k t_i$, for $t_i\in\mathbb Z$, since the step increments are
periodic and the grid is connected. A walk of $2k$ identical
steps of any sign vector gives
$\left|\sum_i \sigma_i t_i\right|\le1$ for every sign vector
$\sigma$, hence $\sum_i |t_i|\le1$.
If all $t_i=0$ the lift descends to $P_d$. Otherwise just one
$t_i$ is $\pm1$, and the same walk attains equality from every
starting vertex. Every step in that walk must then have image
increment $\sigma_i t_i$. This holds for every sign vector and
starting point, giving projection up to an automorphism as
claimed.
\end{proof}

\subsection{Binary and ternary choices}

When the diagonal is fixed, coordinate projections let a variable
choose a truth value and a clause choose a literal. Edges between
these blocks enforce consistency.

For each variable use a separate $P_2$, sharing just the diagonal
$Q$. For each clause of a 3-CNF formula use a separate $P_3$
with the same diagonal if $k\ge4$. For $k=3$ we use the following
subgraph instead. Label both shores by $0,1,2$ so that opposite
labels are adjacent exactly when different. Keep all tuples
with at most two distinct entries, together with the one
left-hand tuple $x=(0,1,2)$ and its incident edges. The
non-full tuples are the union of the three copies of $P_2$
where all coordinates except coordinate $i$ agree, for
$i=1,2,3$.

If the diagonal is fixed pointwise, Lemma~\ref{lem:power}
gives one projection on every ordinary block. In the exceptional
block the projection on split $i$ either chooses coordinate $i$
or the repeated pair of coordinates. The two right neighbours
of $x$ in that split have the pair equal to $x_i$ and the
singleton taking the two other possible values. Choosing the
pair therefore excludes $x_i$ at $x$. Choosing the singleton
forces $x_i$. Exactly one split chooses its singleton, so the
entire exceptional block also acts as one of the three
coordinate projections.

A variable selects its truth value and a clause selects a
literal to be true. For each occurrence forbid the one joint
choice in which that literal is selected and its variable
makes it false. This needs just one edge. Choose two left
labels $p_0,p_1$ and two right labels $q_0,q_1$ inducing all
cross edges except $p_1q_1$, using four consecutive vertices
of $Q$. In the variable block take the tuple with $p_1$ in the
forbidden position and $p_0$ elsewhere. In the clause block
take the tuple with $q_1$ in its forbidden position and $q_0$
elsewhere. Join them. Only tuples with two distinct entries are
needed. Thus the new graph has a homomorphism to $Q$ fixing
the diagonal if and only if the formula is satisfiable.

\subsection{Why a folded diagonal cannot suffice}

The converse requires every surjection to encode such choices. We
show that a folded diagonal leaves too few cycle colours in the
image.

Attach the original pendant leaves of $J$ at the corresponding
diagonal vertices. A satisfying assignment now gives a compaction
to $J$ by the projections and the identity on the leaves. For the
converse, compose a surjection to $J$ with a retraction of $J$
onto $Q$, sending each leaf to either cycle neighbour of its
support. This gives a surjection to $Q$. We show its diagonal
cannot fold, meaning that the length-$2k$ walk on the diagonal
cannot have zero winding. We may pass to a spanning subgraph.
Omit occurrence edges and, in each exceptional block, retain only
edges within the three binary splits and the six edges at $x$.
Keep all ordinary blocks and pendants. A vertex-surjection remains
one on this subgraph. All distances below use these retained edges.

If the diagonal folds, all the ordinary block lifts agree after
adding multiples of $2k$ to match one common diagonal point.
This includes the binary parts of the exceptional blocks,
whose only intersection is the diagonal. The pendants also
lift. Every tuple in these blocks uses fewer than $k$ distinct
entries. Hence it is within $k-2$ of some diagonal point,
by choosing the antipode of an omitted label on its shore.
It is within $k$ of any diagonal point. A pendant is within one
of its support and within $k+1$ of any diagonal point.
Consequently any two tuples are at distance at most $2k-2$,
a pendant and a tuple at most $1+k$, and two pendants at most
$2+k$. For $k\ge4$ all these bounds are at most $2k-2$.
The lifts then occupy at most $2k-1$ consecutive integers,
so the map cannot be onto.

For $k=3$, two pendants at antipodal supports can be at
distance five. We handle them before composing with the
retraction. Call a pendant paired if there is at least one
pendant at the antipode of its support. In the input the only
pairs at distance at least five are such pairs of pendants.
Indeed an exceptional tuple $x$ is within two of \emph{each}
left diagonal vertex via the six right neighbours just described.
It is within three of each right diagonal vertex. Every binary
tuple has a diagonal neighbour. These observations bound all
distances involving $x$ by four, including those to other
exceptional tuples. The earlier bounds apply to the rest.
In the target each paired pendant has a partner at distance
five. By nonexpansion each of those target pendants needs a
paired input pendant as a preimage. Their numbers agree
exactly. Thus all paired input pendants map to target pendants.
Discarding the paired input pendants still leaves preimages
of every cycle colour.

Call the images of the right shore of the input right-hand colours,
even if the map interchanges shores. After that deletion the lifted binary blocks and remaining
pendants have diameter at most four. The only other vertices
are the exceptional left tuples. If the projection onto $Q$
is surjective, the lift must occupy five consecutive integers
with right-hand endpoints, say $0,1,2,3,4$, since three
right-hand colours are needed. The missing residue $5$ must
be supplied by some exceptional $x$. All six right neighbours
of this $x$ must therefore be at the endpoints $0$ or $4$.
Within each split its two right neighbours have distance two
in the same binary block, so they have the same lifted value.
Their two left diagonal neighbours have distinct labels, and
must have equal lifted value, either both $1$ or both $3$.
The three splits give all three pairs of labels. It follows
that all left diagonal vertices have the same lift. Every
right vertex in the lifted graph has a left diagonal neighbour,
so the right vertices cannot occupy both $0$ and $4$. This
is the desired contradiction.

\begin{proof}[Conclusion of Theorem~\ref{th:cycle}]
A nonfolded diagonal maps by an automorphism of $Q$. Normalize
by its inverse. The selector construction therefore recovers a
satisfying assignment. Conversely a satisfying assignment gave
a compaction. All graphs constructed are connected and bipartite.
This proves both decision assertions from 3-SAT.

For a disconnected target $H$ add one exact copy of each other
component as an input component. A solution must assign components
by a permutation. Follow the permutation cycle containing the
special component and compose its maps. This gives a surjection
of the original input to $J$, or a compaction in the compaction
case. The converse uses identities on the extra components.
Thus decision hardness transfers. Theorem 1 of~\cite{DGGJ}
now gives the AP lower bounds.
\end{proof}

\section{Surjections when hexagons are present}\label{sec:hex}

In this section $J$ is connected, bipartite, square-free, and has
a cycle. We show that $\shc(H)$ is $\sat$-hard for any fixed
loopless square-free $H$ having $J$ as a component. The extra arguments here concern
the equality case of the distance estimates, when a route of
length three runs parallel to a path of length three. All sets,
graphs and maps used to choose the construction are of bounded
size depending only on the target.

\subsection{Two ways to transfer hardness from one component}

To prove hardness for a disconnected target, we must isolate the
cyclic component. The transfer depends on whether the construction
tests existence or counts minimum cuts.

We use the decision argument at the end of
Theorem~\ref{th:cycle} whenever we have a decision reduction on
connected inputs. For cut reductions we need the following
localized version of Theorem~\ref{th:anchor}.

\begin{lemma}\label{lem:local}
Suppose $B$ is a fixed connected graph containing a vertex $w$
with three distinct designated neighbours $a_1,a_2,a_3$.
Write $T=\{w,a_1,a_2,a_3\}$. Call $f:B\to J$ feasible if
\begin{equation}\label{eq:local}
 V(J)=f(V(B))\ \cup\ \bigcup_{c\in T}N_J(f(c)).
\end{equation}
If at least one such homomorphism exists and every such
homomorphism maps $a_1,a_2,a_3$ distinctly, then
$\sat\ap\shc(H)$ for every loopless square-free $H$ having
component $J$.
\end{lemma}

\begin{proof}
Use $B$ in the slot for $J$ and exact copies of all other
components. Enumerate maps of this fixed part to $H$ that
assign components bijectively and cover all vertices, allowing
the four neighbourhoods as in \eqref{eq:local} in the component
receiving $B$. Such a map exists. Following the permutation cycle
containing $B$ and composing as in Theorem~\ref{th:cycle} gives
a feasible map into $J$, since images of neighbourhoods lie in
neighbourhoods. Thus the original map already has three distinct
selected neighbour colours. Each has degree at least two.
Otherwise every neighbour of the corresponding $a_i$ maps to the
colour of $w$, so we can change $a_i$ to the colour of another
$a_j$. Its old colour is still available in the neighbourhood
of $w$, and the only lost neighbour colour is already present
at $w$. This contradicts distinctness.

Choose among the enumerated maps one maximizing the sum of the
four degrees. Use only these four positions for the private
pendants, with multiplicities $N$ times the chosen degrees.
The same inequality \eqref{eq:entropy} gives the desired degree
vector at every maximizer. In the cut construction use these
degrees for \eqref{eq:calibrate}. Every possible extra colour
lies in one of the four neighbourhoods, so the enumeration
includes all restrictions of actual surjections. At a maximizer
the private pendants cover all four neighbourhoods except for an
exponentially small fraction. Apply \eqref{eq:cut} and the proof
of Theorem~\ref{th:anchor}, with $K$ the number of maximizing
maps in this enumeration.
\end{proof}

In particular we can use any single-component instance of
Theorem~\ref{th:anchor} under (D). Take $B=J$ with the four
positions chosen there. Condition \eqref{eq:local} ensures the
image of the designated connected dominating set still dominates,
so its minimum cardinality forces injection.

\begin{lemma}\label{lem:domcycle}
If a cycle $Q$ dominates $J$ and $J$ retracts onto $Q$, then
existence of a surjection to $J$ is $\np$-hard on connected
inputs. For a dominating hexagon the retraction is automatic.
\end{lemma}

\begin{proof}
Use the selectors of Section~\ref{sec:cycle} at $Q$ in a copy
of $J$. A satisfying assignment extends the identity. Conversely
compose with the retraction. For $|Q|\ge8$ every off-cycle vertex
of the copy plays the role of a pendant in the diameter argument,
using just one of its edges to $Q$.

For a dominating hexagon every outside vertex has a unique
neighbour on $Q$, by square-freeness and bipartiteness. Outside
edges can join only those attached at antipodal positions.
For each antipodal pair map the outside vertices there to the
two internal vertices of one of the length-three routes between
these positions, respecting the attachment. This is a retraction.
An outside nonleaf can reach its support's antipode in two steps,
so the only pairs at distance five even in the enlarged input
are pairs of actual pendants at antipodal supports. Such pairs
in the target are still at distance five, since the hexagon
is a retract. The paired-pendant argument and the rest of the
proof of Theorem~\ref{th:cycle} apply.
\end{proof}

\subsection{Reducing to a path with parallel routes}

We reduce the remaining case to a dominating path. Shortcuts along
the path either yield an earlier hardness construction or leave
parallel routes of equal length.

Write $D=D(J)$ for the nonleaves. Choose a smallest connected
dominating set $S$ that is a vertex-surjective image of $D$.
We use the same letter for an induced subgraph and its vertex
set. The choice is possible since $D$ itself works.
A single vertex or edge cannot dominate $J$, since $J$ is bipartite
with a cycle and has no four-cycle. If $S$ contained a leaf of $J$,
we could map it to another neighbour in $S$ of its support. The
smaller image would still dominate $J$, contradicting minimality.
If any
minimum choice branches, apply Lemma~\ref{lem:local} using
Theorem~\ref{th:anchor} with test $D$. If it is a cycle of
length at least eight, the restriction of $D\to S$ to $S$
is a cycle automorphism. Otherwise the fold and its distance-one
extensions cannot cover the cycle. No leaf of $J$ lies on $S$,
so the retraction extends to $J$. Lemma~\ref{lem:domcycle}
applies, and also handles a hexagon. From now on assume
\emph{every} minimum choice is a path. Write one such path as
$s_0,\ldots,s_r$. As before $r\ge3$ since $J$ has a cycle,
and $S\subseteq D$.

An outside nonleaf is on a two- or three-edge route between two
vertices of $S$, internally disjoint from $S$. We call the
index difference its span. A route of length two has span at
least four and one of length three has span at least three.
Call a route strict if its span exceeds its length. We show we
can dispose of all strict routes.

For $r\ge6$ the diameter of $D$ is at least $r$ by the choice
of test. In fact only $s_0,s_r$ can attain this distance. As
in \eqref{eq:diam}, for an outside vertex and a path vertex
the sum of the two bounds via the route ends is at most $2r$.
Equality requires span and length both three and a path endpoint
opposite a route reaching the other end of the path. The closer
route end then gives distance at most $r-3+2<r$.
For two outside vertices the sum of the bounds via both left
and both right ends is at most $2(r-3)+6=2r$. Equality requires
both intervals to have length three and to be $[0,3]$ and
$[r-3,r]$, since both displacements of the respective ends
must be $r-3$. The inner ends give distance at most
$2+(r-6)+2<r$. Thus no strict route is possible, since it
would shorten the endpoint distance too.

For $r\le5$ the following small alternatives suffice.
\begin{itemize}
\item If there is a two-edge route, use $S$ plus that route
as a new test in Theorem~\ref{th:anchor}. It is dominating,
has at most seven vertices and diameter less than $r$ (a
hexagon with at most one pendant edge). A minimum dominating
image cannot be a path. Such a path would be shorter than
$S$, hence also a surjective image of $D$ by folding $S$
onto it. A singleton is impossible in a graph with a cycle
and no triangles or squares. A cycle image can only be a
hexagon, handled by Lemma~\ref{lem:domcycle}. A branch gives
Lemma~\ref{lem:local}.
\item The only remaining strict possibility is $r=5$ and
a three-edge route from $s_0$ to $s_5$. All outside vertices
now have unique supports on $S$. Outside edges join vertices
whose supports differ by three or five. No outside vertex
can have two neighbours with the same support, by square-freeness.
If all outside edges form a matching, $S$ and the strict route
give a dominating retract $C_8$, since every remaining such
edge can be placed on a three-edge walk between its supports.
Outside isolates can be sent to neighbours of their supports.
\item If an outside vertex is shared between routes, up to
reversal the two routes are
$s_0,x,y,s_5$ and $s_0,x,z,s_3$. Use $S$ and these vertices
as a test. It is an eight-cycle with an extra two-edge path
between antipodes $x,s_3$, so its diameter is at most four.
Again a path is impossible as a minimum dominating image.
The only cycle options have lengths six and eight. The test
cannot map onto an eight-cycle. Its own eight-cycle cannot
map by an automorphism due to the two-edge path, and a fold
plus one vertex does not cover. This leaves a hexagon or a
branch as above.
\end{itemize}
Here and below when a test is itself dominating we use its
inclusion into $J$ to bound the minimum size of an image.

With no strict route the following description is exact.
Each outside vertex has just one support on $S$. An outside edge
runs parallel to an interval $[i,i+3]$. A vertex cannot be in
two such edges, since equal supports at the far ends create a
square and opposite directions give a four-edge walk across a
span of six, shortening the endpoint distance in the case
$r\ge6$. Thus $J$ consists of
\begin{itemize}
\item $S$, with any number of leaves attached to its vertices,
\item internally disjoint additional paths of length three
between $s_i,s_{i+3}$ for various $i$, with arbitrary multiplicity.
\end{itemize}
There is at least one additional path. For $r=3$ we have a
dominating hexagon. Assume $r\ge4$. Each internal vertex of
an additional path has degree exactly two. Each cycle of length
six consists of two parallel routes, since using an additional
path forces its whole length and the other three edges must
span the same interval. Every such hexagon is a retract of
$J$. Fix its routes, send the corresponding main interval to
one of them if necessary, extend along the main path, and use
the resulting three-edge walks for the unused routes. This
observation allows us to use the selectors at any such
hexagon. If their diagonal has a simple six-cycle as image,
composition with its retraction gives a satisfying assignment.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.18cm,y=.95cm,
  v/.style={circle,draw=ink,fill=white,inner sep=2pt,thick},
  a/.style={v,fill=accent,draw=accent}]
\foreach \i in {0,...,6}{
 \node[v,label=below:$s_{\i}$] (s\i) at (\i,0) {};
}
\foreach \i/\j in {0/1,1/2,2/3,3/4,4/5,5/6}
 \draw[ink,thick] (s\i)--(s\j);
\node[a,label=above:$x$] (x) at (2,1) {};
\node[a,label=above:$y$] (y) at (3,1) {};
\draw[accent,very thick] (s1)--(x)--(y)--(s4);
\draw[accent,dashed,->] (x)--(s2);
\draw[accent,dashed,->] (y)--(s3);
\foreach \i/\j in {0/-1,6/7}{
 \node[v] (l\i) at (\j,0) {};
 \draw[ink] (l\i)--(s\i);
}
\end{tikzpicture}
\caption{A route parallel to $s_1,s_2,s_3,s_4$. The support of
$x$ is $s_1$, even though folding the route sends $x$ to $s_2$.
The dashed arrows illustrate the fold. In the input we reserve
one place at each of $s_1,s_4$ for the route. A fold loses both
places, which is why the endpoint counts matter.}
\end{figure}

\subsection{The profile of a competing path}

The construction must work even if a map chooses a different
dominating path. We show that the numbers of vertices to cover at
successive positions are fixed up to reversal.

Let $c_t$ count the outside vertices supported at $s_t$,
including all pendant leaves there. If another induced dominating
path $P$ has $r$ edges, contains no leaf of $J$ and is read in
either direction, its corresponding profile is $c$ or its
reversal. Here are the details.

First the degree sum on $P$ is at least that on $S$, since every
outside vertex needs at least one edge to $P$. It cannot be
larger, since every vertex added to $S$ in forming $P$ has degree
two and every removed vertex has degree at least two. Thus
outside supports on $P$ are unique and all vertices of degree
at least three are retained. The retained main vertices occur
monotonically along $P$. Consecutive indices differ by one
or three in absolute value. A direction change requires steps
of different lengths to avoid repeating a vertex. In a turn
using lengths one and three, two retained indices differ by
two with their intermediate index skipped in the turn. If that
intermediate vertex were outside $P$ it would have two supports.
If inside it would give a cycle in the induced path.

The only way a prefix $s_0,\ldots,s_{t-1}$ of positive length
can be omitted is as follows. No support of an actual leaf can
be omitted, because that leaf is outside $P$. Hence $s_0$ has
degree two with one extra route $s_0,x,y,s_3$. The omitted
internal main vertices have degree two, so $t\le2$ by domination
of $s_1$ if $t\ge3$. The vertex $s_3$ is retained by its degree.
If $t=1$, the unique-support condition at $s_0$ leaves $x$
outside and forces $y$ inside. If $t=2$, domination of $s_0$
and connectivity force $x,y$ inside. Thus the retained chain
has to end at $s_3$, because of the extra tail there. It starts
at $s_t$ by monotonicity. Since $r\ge4$ there is also a missing
suffix. Applying the same argument there gives $t=r-3$.
In particular $r=4$ or $5$. The two omitted end lengths
are equal. In the first case the retained chain is $s_1,s_2,s_3$
with one new vertex on either side. In the second it is $s_2,s_3$
with two on either side. Thus the retained vertices keep their
positions up to reversal. If no end is omitted,
monotonicity already gives the same positions, since each step
of length three uses exactly three edges. In all cases the
replacement vertices have degree two and the profile is
unchanged up to reversal.

\subsection{A single six-cycle in the input}

We keep one parallel route to force a six-cycle in the image. The
path profile tells us how many leaves to attach so that a folded
cycle cannot cover the target.

Select one extra route at $[i,j]$, $j=i+3$. Let $R$ be $S$ with
just this extra route. It has $r+3$ vertices. It is an image of
$D$, by folding all other additional paths onto the corresponding
main intervals. To $R$ add
\begin{equation}\label{eq:budget}
                  c_t-\mathbf1_{t=i}-\mathbf1_{t=j}
\end{equation}
pendants at $s_t$ for every $t$. Call this fixed base $B$.
It has a surjection to $J$ by construction, since the two
reserved outside vertices were included on the chosen route.
The unique pair at distance $r$ in $R$ is $s_0,s_r$. Indeed
$R$ is a hexagon with one or two tails at opposite positions.

Suppose a map of $R$ has a dominating image and the hexagon
fails to map to a simple hexagon. The image of the hexagon
then has at most four vertices. In a bipartite graph without
squares a closed walk of length six other than a simple
six-cycle reduces to backtracks. The image of $R$ consequently
has at most $r+1$ vertices. By composition from $D$ it must
be a minimum dominating image, hence a path of length $r$.
Its endpoints have to come from $s_0,s_r$. Thus the main
path maps bijectively and the chosen extra route folds onto
its interval. The image path has no target leaf by minimality,
so its outside profile in this order is
\begin{equation}\label{eq:reverse}
                  c'_t=c_t\quad\text{for all }t,
        \qquad\text{or}\qquad c'_t=c_{r-t}\quad\text{for all }t.
\end{equation}

\paragraph{An end route, $r\ge5$.}
If there is a route at either end, reverse if needed to
have $i=0,j=3$. Use Lemma~\ref{lem:local} on $B$ with
$w=s_3$ and the three neighbours of $w$ in $R$.
For any feasible map, the image of $R$ dominates, since the
extra colours are adjacent to its image. A fold as above would
allow extra colours only at support positions $2,3,4$ in the
image path. At position zero the budget \eqref{eq:budget}
forces $c'_0\le c_0-1$, requiring reversal and $c_r<c_0$.
But at position $r\ge5$ the budget gives $c'_r\le c_r$,
a contradiction.

A nonfolded map with dominating image must be injective on
$R$. To see this, give vertices of $D$ their natural levels
$0,\ldots,r$, increasing by one along all the forward routes.
Any connected dominating set containing a hexagon uses all
levels $1,\ldots,r-1$ and two extra vertices at the interior
levels of that hexagon. In this count we may remove any target
leaves from the set, since their supports remain in it. If
$s_0$ is absent it has no pendant leaf, hence there is a route
$s_0,x,y,s_3$. Dominating $x$ requires $x$ or $y$.
Neither can be on a hexagon avoiding $s_0$. We can charge
one of them as surplus at levels one and two. Indeed if
both are present, dominating $s_1$ needs another vertex in
these levels. If just $y$ is present, connectivity from level
one to level three also requires a different level-two vertex.
It is impossible to have just $x$, since it would be isolated.
If the hexagon already used extra vertices at level two, it
starts at $s_1$ and both $x,y$ lie off that hexagon, so the
charge is still additional. The
symmetric charge at the other end is disjoint for $r\ge5$.
This gives at least $(r-1)+2+2=r+3$ vertices.
The image of $R$ therefore has full size. This proves the
distinctness required by Lemma~\ref{lem:local}.

\paragraph{Selectors on the chosen route.}
For all remaining cases use $B$ with the hexagon selectors
of Section~\ref{sec:cycle}, anchored on the chosen route and
its main interval. A satisfying assignment gives a surjection.
A simple hexagon as the image of the diagonal yields a satisfying
assignment by the retraction argument. To exclude other images
we record two elementary facts about these selectors on a
bipartite square-free target. We ignore occurrence edges when
establishing the facts.

\begin{enumerate}
\item Every vertex of the binary blocks has a diagonal neighbour.
If the three left diagonal images are not all equal, then the
image of each exceptional left tuple $x$ is adjacent to a
diagonal image as well. Indeed, the two right neighbours of $x$
in each split have a common left neighbour in that binary block,
obtained by taking a common neighbour coordinatewise with the
repeated coordinates equal. If their images differ,
square-freeness makes this binary vertex have the image of $x$.
If all three pairs agree within their splits, the common
right image in each split is adjacent to the images of two
different left labels and to the image of $x$. If $x$ maps
to a left diagonal image we are done. Otherwise any two splits
have a shared left label, so the common right images agree
by square-freeness. Since at least two left diagonal images
differ, their unique common neighbour is a right diagonal image.
This proves the assertion.
\item If the diagonal maps to a path of length three by folding
its two routes onto each other, no new selector vertex hits
an outside vertex supported at an endpoint of this interval
on the competing path. For a binary block, label both shores as
in Section~\ref{sec:cycle}, using $a,b,c$ as the three labels.
Suppose the two diagonal positions with label $c$, right and
left, map to the endpoints $A,D$ of $A,B,C,D$ in that order.
The other left diagonal positions then map to $B$ and the
other right ones to $C$. An outside colour $X$ supported at
$A$ could occur only on a left tuple $(a,b)$ or $(b,a)$.
Assume the former by symmetry. Its right neighbour $(b,a)$
has a colour $Y$ adjacent to $D$ and $X$. We have $Y\ne C$,
since the only common neighbour of $A,C$ is $B$.
The right tuple $(b,c)$ must map to $A$, since it is adjacent
to $(a,b)$ and the left diagonal $(a,a)$, of distinct colours
$X,B$. Similarly the left tuple $(c,b)$ must map to $D$,
using its neighbours $(b,a)$ and the right diagonal $(a,a)$
of distinct colours $Y,C$. But $(b,c)$ on the right and
$(c,b)$ on the left are adjacent, whereas $A,D$ are not.
The other endpoint follows by exchanging shores.

For a full tuple the argument in item 1 either duplicates a
binary image, gives a diagonal colour, or gives adjacency to
the common neighbour of the two different left diagonal images.
That common neighbour is internal on the length-three path.
An outside vertex with unique support at an endpoint is
therefore impossible.
\end{enumerate}

We first check that a nonsimple diagonal gives a dominating
image of $R$. For $r=4$ the tail has one edge. Choose the left
shore of the selector to contain the position on the hexagon
where the tail attaches. If all left diagonal images coincide,
every vertex of the input maps within distance two of this
colour. This includes the tail with its pendants. No such
vertex of eccentricity two exists in $J$, since $J$ retracts
to its chosen hexagon of radius three. Otherwise item 1 gives
domination by the image of $R$.

For $r\ge5$ we are in the case where all routes are internal,
so $s_0,s_r$ have actual pendant leaves. The target has a
pair of pendants at distance $r+2$, by the level assignment.
In the input, the only pairs this far apart are pendants at
the two ends. Indeed each selector vertex is within three
of each diagonal position in its block, including the
exceptional tuple by its two-step paths to all left diagonal
positions. Its distance to an end pendant is at most
$3+1+\max(i,r-j)<r+2$, and the selector itself has diameter
at most four by the hexagon argument. For pendants at
positions on the main path, distance to such a selector is
bounded by four on the interval and by the corresponding
tail bound elsewhere. Consequently the main path between
preimages of the two target pendants maps geodesically.
In particular the diagonal cannot have three identical
left images. Item 1 again gives domination.

Thus in both cases the image dominates. We can now apply \eqref{eq:reverse}. The folded diagonal spans
the interval of length three. Item 2 shows that at its two
endpoints \eqref{eq:budget} forces $c'_i<c_i$ and $c'_j<c_j$.
Thus the profiles must be reversed. Both reflected positions
$r-i,r-j$ need more colours than their pendant budgets.
By items 1 and 2, only the two internal positions $i+1,i+2$
can receive such help. The reflected positions are three
apart, a contradiction. This proves decision hardness in
the remaining cases.

\clearpage
\section{Classification and scope}

\begin{theorem}\label{th:result}
For every loopless square-free $H$ and for each of $\shc(H)$
and $\ccp(H)$ separately, the count is
\begin{enumerate}
\item in $\fp$ if all components are stars,
\item $\bis$-equivalent if all components are caterpillars and
at least one is a nonstar,
\item $\sat$-equivalent otherwise.
\end{enumerate}
\end{theorem}

\begin{proof}
A nonbipartite component gives $\sat$-hardness by component
extraction (Theorem~\ref{th:surj}) and the Hell--Ne\v set\v ril decision
dichotomy~\cite{HN} with~\cite{DGGJ}. For a bipartite target
containing a cycle, Section~\ref{sec:hex} handles surjections
even in the presence of hexagons. For compactions,
Theorem~\ref{th:shortcut} applies when some $D_i$ branches,
and otherwise each cyclic component has the form in
Theorem~\ref{th:cycle}. The forest case was proved separately.
\end{proof}

The three cases coincide with those for retractions
\cite[Theorem 18]{FGZR}. For noncaterpillar trees the hardness
proof uses only inputs with solutions. The cycle constructions
use the existence of a solution itself.

\paragraph{Open questions.}
Do surjections and compactions have the same approximation degree
for every loopless bipartite target? A four-cycle breaks a key
step of the cut argument. Two distinct colours can then have
more than one common neighbour.

For ordinary counts, which targets are $\bis$-equivalent and
which are harder? Even the subdivided three-leaf star leads to
the ferromagnetic Potts model~\cite{GJ}. Can an approximate
counter for a fixed $H$ be used directly to sample its colourings?
By Theorem~\ref{th:main}, an example with an FPRAS but no PAS
would imply an FPRAS for $\bis$.

\clearpage
\small
\bibliographystyle{linkedtitles}
\bibliography{references}
\end{document}